\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{xcolor,tikz}
\definecolor{ink}{HTML}{124B64}
\usepackage[colorlinks,allcolors=ink,pdftitle={Weighted throughput of equal-length jobs by successive quotas},pdfauthor={Marcus Ritt}]{hyperref}
\usepackage[capitalise]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\V}{\mathcal V}
\newcommand{\OT}{\widetilde O}
\newcommand{\HH}{\mathcal H}
\newcommand{\id}{\mathrm I}
\allowdisplaybreaks[1]
\title{\bfseries Weighted throughput of equal-length jobs\\by successive quotas}
\author{Marcus Ritt\thanks{Instituto de Inform\'atica, Universidade Federal do Rio Grande do Sul, Porto Alegre, Brazil.}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We seek a maximum-weight subset of $n$ equal-length jobs that can be scheduled without preemption on one machine. Release dates, deadlines and nonnegative weights are arbitrary. We improve Baptiste's $O(n^7)$ time bound to $n^{6+o(1)}$ using only elementary operations.

We group consecutive jobs in deadline order and reuse parts of the dynamic programming tables for shorter prefixes. Each table entry reserves a time slot for another job. We partition the jobs into classes by deadline and scan them in decreasing release order. When the jobs of a class are eligible for the same slots, it suffices to choose a quota, the number of its heaviest jobs to use. Choosing quotas successively lets us keep a single count of unfilled slots.

If a max-plus product of order $m$ with attaining indices takes $\OT(m^\alpha)$ time, our algorithm takes $n^{3+\alpha+o(1)}$ time. The bounds in a recent preprint by Liu give $n^{5.8549+o(1)}$ deterministically and $n^{5.8543+o(1)}$ in expectation. For integer weights bounded by a constant, we obtain $\OT(n^{9/2})$ time using only elementary operations.
\end{abstract}

\section{Introduction}
Consider $n>0$ jobs on a single machine. Job $x$ has a release date $r_x$, a deadline $d_x$, a nonnegative weight $w_x$ and a processing time $p>0$ common to all jobs. We seek a maximum-weight subset and a schedule assigning its jobs disjoint intervals $[t,t+p)$, each satisfying $r_x\le t$ and $t+p\le d_x$ for the assigned job $x$. Equivalently, we may minimize the total weight of tardy jobs, since we can append the remaining jobs after all releases and deadlines.

Baptiste~\cite{baptiste} gave an $O(n^7)$ algorithm for this problem. His dynamic program considers the jobs in deadline order. For each prefix it tabulates the maximum weight schedulable between two time boundaries, with rows indexed by start times and columns by end times. There are $O(n^2)$ choices for each boundary and $O(n^2)$ possible starts for the newly added job. We show how to share these calculations across prefixes, reducing the running time to $n^{6+o(1)}$.

Baptiste et al.~\cite{preemptive} gave an $O(n^4)$ algorithm when preemption is allowed and asked whether the $O(n^7)$ bound for the nonpreemptive problem could be improved. We answer this question affirmatively for arbitrary weights. For equal weights, Chrobak et al.~\cite[Section~5 of the extended version]{unweighted} gave an $O(n^5)$ algorithm without preemption.

\subsection{Results}

Write $[n]=\{1,\ldots,n\}$. To bound the number of time points, let
\[
 P=\min\bigl\{|\{r_x\bmod p:x\in[n]\}|,\ |\{d_x\bmod p:x\in[n]\}|\bigr\}.
\]
Throughout, $L=\log(2n)$ and logarithms are binary. The notation $\OT$ suppresses polylogarithmic factors.

A single max-plus matrix product suffices to add a job to a prefix. For matrices $A$ and $B$, this product has entries $\max_k\{A_{ik}+B_{kj}\}$. To recover a schedule we also need an index $k$ attaining each maximum.

\begin{theorem}\label{thm:main}
Suppose a square max-plus product of order $m$ with attaining indices takes $\OT(m^\alpha)$ time, where $2\le\alpha\le3$. We can construct an optimal schedule in time
\[
 n^3P^\alpha\, 2^{O(\sqrt{L\log(2L)})}.
\]
For Las Vegas products the time bound holds in expectation.
\end{theorem}

Since $P\le n$, the running time is $n^{3+\alpha+o(1)}$. \Cref{tab:bounds} gives the unrestricted exponents. The last two rows are conditional on the product guarantees in Liu's preprint~\cite[Theorem~1.1 and Appendix~G]{liu}.

\begin{table}[ht]
\centering\small
\setlength{\belowcaptionskip}{6pt}
\caption{Time for arbitrary weights and dates. Times in the last row are expected.}\label{tab:bounds}
\begin{tabular}{@{}lcc@{}}
\toprule
Product routine & One product & Optimal schedule\\
\midrule
Elementary & $O(m^3)$ & $n^{6+o(1)}$\\
Liu, deterministic & $O(m^{2.8549})$ & $n^{5.8549+o(1)}$\\
Liu, Las Vegas & $O(m^{2.8543})$ & $n^{5.8543+o(1)}$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}\label{thm:integer}
For integer weights in $[0,W]$, let $d$ count the distinct weights and put $U=\min\{P,W+1\}$. Using only elementary operations, we can construct an optimal schedule in time
\[
                 \OT\!\left(n^{7/2}P U^2\min\{\sqrt d,n^{1/6}\}\right).
\]
\end{theorem}

For fixed $W$ we have $d,U\le W+1$, giving $\OT(n^{7/2}P)$ time and hence $\OT(n^{9/2})$ in the worst case. In particular, setting all weights to one improves the $O(n^5)$ bound of Chrobak et al.~\cite[Section~5 of the extended version]{unweighted} for the unweighted problem.

\subsection{How we share work across prefixes}

We recursively group consecutive jobs in deadline order (\cref{sec:deadline-tree}). Within a group we update only the columns for end times between its first and last deadlines. For earlier end times every job in the group meets its deadline if it fits. We can therefore process these jobs in release order, reusing columns from the tables for shorter prefixes of the job sequence.

We represent schedules by paths through time points (\cref{sec:path-reports}). An edge from $u$ to $v$ reserves a slot $[u,u+p)$, called a \emph{placeholder}, and uses a saved table to schedule jobs between $u+p$ and $v$. We partition the jobs into \emph{classes} in deadline order and scan them in decreasing release order. When the jobs of a class can fill the same placeholders, we need only decide how many to use, since we can take the heaviest ones.

We call this number the class's \emph{quota} (\cref{sec:quotas}). The difficulty is to avoid enumerating a quota for every class at every step. As the path advances, some classes can no longer fill new placeholders. We settle their contribution and carry forward the number of placeholders still open to the remaining classes. For integer weights we exploit the fact that successive distinct finite values in a row differ by at least one (\cref{sec:integer}).

\subsection{Computational model and notation}

We count operations on a word RAM with polynomially bounded indices. We allow exact copying, addition, subtraction and comparison of real numbers. In max-plus arithmetic we write $\oplus$ for maximum, juxtaposition for matrix multiplication and $\id$ for the identity matrix. We set $\max\emptyset=-\infty$. Adding a scalar to a matrix shifts all finite entries.

Liu's algorithm computes min-plus products of finite real matrices and returns an index attaining each minimum. Negating inputs and outputs converts a min-plus product to a max-plus product. To handle $-\infty$, choose $K>0$ greater than the absolute value of every finite input and replace each $-\infty$ by $-4K$. Any sum using a replacement is below $-3K$, whereas a sum of two finite inputs exceeds $-2K$. We can thus identify entries equal to $-\infty$ and recover an attaining index for every finite entry. The bounds on the number and sizes of products hold for any choice among ties. For randomized products we use fresh randomness on each call, so the expected running-time bound holds even conditional on the outcomes of all previous calls.

\section{Time points and strict tables}\label{sec:strict}

Discard jobs with $r_x+p>d_x$ or zero weight. If none remain, return the empty schedule. For a fixed order $x_1,\ldots,x_\ell$ of selected jobs, start each job as early as possible. Job $x_i$ then finishes at
\[
 \max_{h\in[i]}\{r_{x_h}+(i-h+1)p\}.
\]
Thus the comparisons $r_x+qp\le d_y$ for $x,y,q\in[n]$ determine whether an order is feasible.

\subsection{A common grid for both algorithms}

To keep the time grid small even when release dates are far apart, we split the jobs into components. Scan jobs in release order. Start a new interval $[r_x,r_x+2p]$ for the first job and whenever $r_x$ exceeds the current right endpoint. Otherwise extend the interval by $2p$. Each interval and its jobs form a component. A component with $m$ jobs has an interval $[A,B]$ of length $2mp$.

Choose an optimal schedule minimizing the sum of the selected jobs' start times. We show that all selected jobs of each component finish in that component. Induct over components. Earlier components are done by $A$ and later ones cannot start by $B$. We maintain the invariant $t+2ap\le B$, where $t$ is the preceding completion time, initially $A$, and $a$ is the number of selected jobs of this component still to be scheduled. It holds initially since $a\le m$. Suppose $a>0$ and let $u$ be the minimum release date of these jobs. Each contributed $2p$ to the interval at or after $u$, so $u+2ap\le B$. The next selected job starts strictly before $\max\{t,u\}+p$, since otherwise we could move the job released at $u$ into the vacant slot beginning at $\max\{t,u\}$. The next completion is therefore at most $B-2(a-1)p$, preserving the invariant. We may clip deadlines to $B$ and solve the components separately.

Within each component, subtract $A$ from all release dates and deadlines. Let $\rho_0<\cdots<\rho_{P'-1}$ be the distinct release residues, including $\rho_0=0$. In an earliest schedule, each job finishes an integer multiple of $p$ after some release date. We may therefore round each deadline $qp+z$, $0\le z<p$, down to $qp+\rho_i$, where $\rho_i$ is the largest release residue at most $z$. Replace each release date and deadline $qp+\rho_i$ by $(q+1)P'+i$ and use duration $P'$. This transformation preserves all comparisons for an order. The first release is $P'$ and the last possible endpoint is $(2m+1)P'$. We can find each quotient $q$ by repeated subtraction, without division. Since $q\le 2m$, computing all quotients takes $O(n^2)$ operations in total.

Reversing time by $(r_x,d_x)\mapsto(-d_x,-r_x)$ preserves feasibility. Apply the construction in both directions and choose the one with the smaller maximum processing time $P'$ over all components. This maximum is at most $P$, since translation preserves equality of residues and clipping leaves releases unchanged. Reverse the recovered order if necessary.

It suffices to prove the running-time bounds for a single component, since each local duration is at most the original $P$ and $\sum_i m_i^a\le n^a$ for component sizes $m_i$ and $a\ge1$.

Henceforth we consider one transformed component with $n$ jobs and denote its processing time $P'$ by $P$. As shown above, this duration is at most the original $P$. We use the integer grid
\[
 0,\ldots,N-1,\qquad N=(2n+1)P+1 .
\]
Earliest schedules have integer starts.

\subsection{Inserting the last job in deadline order}\label{sec:edf}

For a job set $S$ and grid points $s,e$, reserve the interval $[s,s+P)$ as a \emph{placeholder}. Let $W_S(s,e)$ be the maximum weight schedulable from $S$ after the placeholder and by time $e$, using only jobs released \emph{strictly} after $s$. We call $W_S$ the \emph{strict table}. All starts are on the grid. If $s+P>e$, set $W_S(s,e)=-\infty$. Otherwise the empty schedule gives value zero. The entry $W_S(s,e)$ is nondecreasing in the column index $e$ and nonincreasing in the row index $s$. Since the first release is $P$, the optimum is $W_{[n]}(0,N-1)$.

Order the jobs by deadline, breaking ties consistently. Given a feasible schedule, we may reassign its selected jobs to the same slots by the \emph{earliest-deadline rule}. We visit the slots in order of increasing start time and assign to each slot the first remaining job in deadline order among those already released. If the chosen job occupies a later slot, exchange it with the job in the current slot. The displaced job is already available and its deadline is no earlier, so it fits in the later slot.

Let $x$ be last in deadline order on $S\cup\{x\}$, with $x\notin S$. For $s<r_x$,
\begin{equation}\label{eq:strict}
 W_{S\cup\{x\}}(s,e)=W_S(s,e)\oplus
 \left(w_x+\max_{r_x\le t\le d_x-P}\{W_S(s,t)+W_S(t,e)\}\right).
\end{equation}
Rows with $s\ge r_x$ stay unchanged. The first term omits $x$. In the second, $t$ is the start of $x$. Since $x$ comes last in deadline order, the earliest-deadline rule implies that every job scheduled after $x$ was released strictly after $t$. Thus the two parts give a term of \eqref{eq:strict}. Conversely, all releases in the left part are below $t$ and those on the right are above $t$. Job $x$ occupies the placeholder $[t,t+P)$ of $W_S(t,e)$. To update all rows with $s<r_x$ at once, multiply the columns of $W_S$ indexed by $t\in[r_x,d_x-P]$ by the rows with the same indices. Direct multiplication costs $O(N^3)$ per job, recovering Baptiste's $O(n^7)$ worst-case bound.

\section{Paths through saved tables}\label{sec:paths}

Number the jobs in deadline order. In \eqref{eq:strict} we update the entire table after each job. Instead, we group consecutive jobs and postpone some column updates until we finish the group (Section~\ref{sec:deadline-tree}). Even columns for end times before the group's first deadline may improve, since a job in the group may finish that early.

Suppose we have processed job~3 but postponed the update of column $t$. To start job~4 at time $t$, recurrence~\eqref{eq:strict} requires $W_{[3]}(s,t)$, whereas we only have $W_{[2]}(s,t)$. We must therefore consider inserting job~3 explicitly as well.

We combine table entries for different prefixes of the job sequence in deadline order (Section~\ref{sec:strict-reports}). Joining the corresponding time intervals end to end gives a path. Its score is the sum of the entries and the weights of jobs inserted into their placeholders (Section~\ref{sec:path-reports}). We call the procedure that maximizes these scores to compute the postponed columns the \emph{column scan}. Section~\ref{sec:tree} derives the running time from its cost. Sections~\ref{sec:scan}--\ref{sec:cost} give the scan algorithm and its analysis.

\subsection{The deadline tree}\label{sec:deadline-tree}

For an integer $g\ge2$, build a balanced tree of degree at most $g$ whose leaves are the jobs in deadline order. Number the nodes on the current path from the root starting at $1$. Node $i$ represents the group of consecutive jobs $[a_i,b_i]$ in its subtree. Traverse the tree depth-first, visiting children from left to right.

The first and last deadlines $D_i=d_{a_i}$ and $F_i=d_{b_i}$ delimit the group's \emph{strip} of table columns $D_i<e\le F_i$, empty for a singleton. Give the root an artificial parent with $D_0=-1$ and $F_0=N-1$ and initialize its strip with $W_{\emptyset}$.

Each group maintains its own strip. On entry, group $i$ copies the columns in $(D_i,F_i]$ from its parent's strip. It then processes each child recursively, updating its own strip after each child returns. A leaf returns its empty strip immediately.

Before the recursive call for group $i$, the parent's strip contains $W_{[a_i-1]}(s,e)$ for all $s$ and $D_{i-1}<e\le F_{i-1}$. After the call, the parent must replace these values by $W_{[b_i]}(s,e)$. The child returns exactly the columns in $(D_i,F_i]$, which the parent copies into its own strip.

We call the earlier end times $E_i=(D_{i-1},D_i]$ the \emph{band} of group $i$. For these end times every job in the group meets its deadline if it fits. The parent saves the columns of $W_{[a_i-1]}$ in $E_i$ on entry and updates them on return using the columns saved for bands $E_1,\ldots,E_i$. If the band is empty, the parent uses the same method to compute the column at $D_i$. We need this column when $F_i=D_i$, since the child's strip is then empty as well (\cref{sec:tree}).

Since all jobs in $[b_i]$ are due by $F_i$, the parent obtains each column with $F_i<e\le F_{i-1}$ by copying the column at $F_i$ and setting infeasible entries to zero wherever the placeholder now fits. After the root returns, its artificial parent thus obtains the entire table $W_{[n]}$.

\subsection{Combining saved tables}\label{sec:strict-reports}

Fix a root-to-node path of $j$ groups. Their bands $E_1,\ldots,E_j$ partition the grid points up to $D_j$ (\cref{fig:deadline-path}).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  group/.style={inner sep=1.5pt,fill=white,text=black!68},
  active/.style={group,text=ink,font=\small\boldmath},
  edge/.style={draw=black!40,thin},
  path edge/.style={draw=ink,line width=1pt},
  band/.style={draw=ink,fill=ink!13},
  strip/.style={draw=black!55,fill=black!2}]
  \foreach \x/\y in {2.8/0,1.2/-0.86,4.4/-0.86,0.4/-1.72,2/-1.72,3.6/-1.72,5.2/-1.72}{
    \pgfmathsetmacro{\dx}{1.6*pow(2,\y/0.86)}
    \draw[edge] (\x-\dx,\y-0.86) -- (\x,\y) -- (\x+\dx,\y-0.86);
  }
  \draw[path edge] (2.8,0) -- (4.4,-0.86) -- (5.2,-1.72);
  \node[active] at (2.8,0) {$[1,8]$};
  \node[group] at (1.2,-0.86) {$[1,4]$};
  \node[active] at (4.4,-0.86) {$[5,8]$};
  \foreach \x/\a/\b in {.4/1/2,2/3/4,3.6/5/6}
    \node[group] at (\x,-1.72) {$[\a,\b]$};
  \node[active] at (5.2,-1.72) {$[7,8]$};
  \foreach \x in {1,...,8} \node[group] at ({0.8*(\x-1)},-2.58) {$\x$};
  \begin{scope}[shift={(7.42,0)}]
    \foreach \x in {0,1.2,4.1,5.8,7.1}
      \draw[black!38,densely dotted] (\x,.31) -- (\x,-2.26);
    \foreach \i/\a/\b in {1/0/1.2,2/1.2/4.1,3/4.1/5.8}{
      \begin{scope}[shift={(0,{-0.86*(\i-1)})}]
        \node[anchor=east] at (-.10,0) {$i=\i$};
        \draw[strip] (\b,-.26) rectangle (7.1,.26);
        \node at ({(\b+7.1)/2},0) {strip};
        \draw[band] (\a,-.26) rectangle (\b,.26);
        \node[text=ink] at ({(\a+\b)/2},0) {$E_{\i}$};
      \end{scope}
    }
    \foreach \x/\t in {0/-1,1.2/d_1,4.1/d_5,5.8/d_7,7.1/d_8}
      \node at (\x,-2.58) {$\t$};
  \end{scope}
\end{tikzpicture}
\caption{The highlighted path to group $[7,8]$ gives $D_1=d_1$, $D_2=d_5$ and $D_3=d_7$ for jobs numbered by increasing deadline. The right panel shows the band $E_i$ and the strip of each group on this path. On the path to its sibling $[5,6]$, $D_3=d_5$ and $E_3$ is empty.}
\label{fig:deadline-path}
\end{figure}

For each ancestor $i<j$, let $J_i$ consist of the jobs in group $i$ preceding its child on the path. Let $J_j$ consist of all jobs in group $j$. These \emph{classes} partition the jobs $[b_j]$ in deadline order. On the highlighted path in \cref{fig:deadline-path}, $J_1=[1,4]$, $J_2=[5,6]$ and $J_3=[7,8]$. Write $c_x=i$ for the class of $x\in J_i$. Thus $d_x\ge D_i$ for every $x\in J_i$.

Put $J_{<i}=\bigcup_{c<i}J_c$ and $J_{\le j}=\bigcup_{c\le j}J_c$. Thus $J_{<i}=[a_i-1]$ for $i\in[j]$ and $J_{\le j}=[b_j]$. We have the columns of $W_{J_{<i}}$ in each band $E_i$ and want the columns of $W_{J_{\le j}}$ in $E_j$, or the column at $D_j$ if that band is empty.

Arrange the saved columns in a square matrix $B$ with rows and columns indexed by the grid points through $D_j$. Write $B_{hi}$ for the block with rows in $E_h$ and columns in $E_i$. Then
\[
 B_{hi}=B(E_h,E_i)=W_{J_{<i}}(E_h,E_i) \qquad (1\le h\le i\le j).
\]
For $h>i$ all entries of $B_{hi}$ are $-\infty$, since the placeholder cannot fit. A dot denotes all rows or all columns, as in $B(\cdot,v)$ or $B(u,\cdot)$. The \emph{block column} $B_{\cdot i}$ comprises all columns in $E_i$.

Consider a finite saved entry $B(u,v)$ with $v\in E_i$. It gives the maximum weight of jobs in $J_{<i}$ released after $u$ that fit in the \emph{gap} $[u+P,v)$ following the placeholder $[u,u+P)$. A job $x$ of class $c_x\ge i$ released by $u$ can fill the placeholder, since $u+P\le v\le D_i\le d_x$.

For example, suppose $B(s,u)$ and $B(u,e)$ are finite, with $e\in E_i$. If $s<r_x\le u$ and $c_x\ge i$, placing $x$ at $u$ gives total weight
\[
 B(s,u)+w_x+B(u,e).
\]
The first term schedules jobs before $u$, job $x$ occupies $[u,u+P)$, and the last term schedules jobs from $u+P$ to $e$. The placeholder at $s$ stays empty. We must fill all later placeholders with distinct jobs released strictly after $s$.

\subsection{Paths and reports}\label{sec:path-reports}

We represent schedules by paths in a directed graph. Its vertices are the grid points in the bands, with $b(v)=i$ for $v\in E_i$. Each finite entry $B(u,v)$ defines an edge $u\to v$ of score $B(u,v)$. The preceding example corresponds to the path $s\to u\to e$.

A \emph{label} $x$ identifies a job that can fill a placeholder. It passes the \emph{release test} at $u$ if $r_x\le u$. Assigning $x$ to $u\to v$ fills the placeholder at $u$ and adds $w_x$ to the edge score. We say that $x$ \emph{pays for} the edge. The edge may end only in a band of index $b(v)\le c_x$.

To select the required columns of $W_{J_{\le j}}$, append the corresponding columns of the max-plus identity to $B$ as the \emph{terminal block column} $B_{\cdot,j+1}=Z$. Each such column forces the path to end at its specified grid point. The path calculation also works for any strictly upper triangular score matrix $B$ and any terminal matrix $Z$ with the same row indices. We use this generality when composing actions in \cref{lem:sub} and when choosing the terminal matrix for the integer-weight algorithm in \cref{sec:integer-scan}.

For a list $A$ of distinct labels, the \emph{action} $\V^A$ maps $B$ to a matrix with the same block structure. To compute an entry of the block $\V^A(B)_{hi}$, $1\le h<i\le j+1$, fix a starting vertex in $E_h$ and a target column in $B_{\cdot i}$.
\begin{enumerate}
\item From the starting vertex follow zero or more \emph{paid} edges $u\to v$ among the bands before $i$. Each requires a distinct label $x\in A$ with
\[
 r_x\le u,\qquad b(v)\le c_x<i.
\]
It scores $B(u,v)+w_x$.
\item Finish with an entry of $B_{\cdot i}$ from the current vertex to the target column. This entry contributes its score without requiring a label.
\end{enumerate}
The chosen entry of $\V^A(B)_{hi}$ is the maximum total score, including the final entry, over these paths. Only labels of classes in $[h,i)$ can pay for edges in this block. For $i\in[j]$ set $\V^A(B)_{ii}=B_{ii}$. Write $A_{[h,i)}$ for the labels of $A$ with $h\le c_x<i$ and $A_{<i}$ for those with $c_x<i$. We call the action \emph{homogeneous} if every label passes the release test at every relevant vertex, so only the class restrictions remain.

In the example $s\to u\to e$, the first edge $s\to u$ is unlabelled. The action starts at $u$, uses $x$ to pay for $u\to e$ and ends with the zero entry of the identity column for $e$.

To compute row $s$ of $W_{J_{\le j}}Z$, we must leave the first placeholder empty and use only jobs released strictly after $s$. We therefore begin with an unlabelled edge $s\to u$, whose score $B(s,u)$ accounts for the \emph{mandatory gap} $[s+P,u)$. From $u$ we apply the action with labels $x\in J_{\le j}$ satisfying $r_x>s$. Maximizing over $u$ in each band $E_h$ and then over $h$ gives the \emph{report} at $s$,
\begin{equation}\label{eq:report}
 \mathcal R(s,\cdot)=
 \bigoplus_{h=b(s)}^j
 B_{b(s),h}(s,\cdot)\,\V^{\{x\in J_{\le j}:r_x>s\}}(B)_{h,j+1}.
\end{equation}

\begin{lemma}\label[lemma]{lem:report}
The reports form the product $W_{J_{\le j}}Z$, with both indices of $W_{J_{\le j}}$ restricted to the union of the bands.
\end{lemma}

\begin{proof}
Consider the part of a report ending at a vertex $e$ before the terminal block column $Z$. If $x$ pays for $u\to v$, it fills the placeholder at $u$. It meets its deadline since $u+P\le v\le D_{c_x}\le d_x$. No job can occur in two gaps, since jobs in the later gap are released after the earlier gap ends. Gaps ending at or before $u$ use only classes below $b(u)\le c_x$, so they exclude $x$. The gap following $x$ and all later gaps exclude $x$ since $r_x\le u$. All selected jobs are released after $s$.

Conversely, take a schedule attaining $W_{J_{\le j}}(s,e)$ and reassign its jobs by the earliest-deadline rule of \cref{sec:edf}. Work backwards from $e$. At each step put $h=b(e)$ and find the last job whose class is at least $h$. If there is none, the initial gap $B(s,e)$ covers the remainder. Otherwise let $t$ be its start. All later jobs belong to $J_{<h}$ and must have been released after $t$, since otherwise one of them would have taken the slot at $t$. They fit in $B(t,e)$. Pay for $t\to e$ with the job at $t$ and repeat with $e$ replaced by $t$. This backward construction gives the required path. Taking the maximum with the terminal scores proves the claim.
\end{proof}

\subsection{The column scan and its total cost}\label{sec:tree}

The scan starts with $B_{11}$. For each subsequent block column $i$, it computes the action and reports using the blocks $B_{hi}$, $h<i$, as the terminal matrix for the preceding bands. If $i\le j$, it then incorporates band $E_i$ and its diagonal block $B_{ii}$.

Every job is a \emph{potential label}. For block column $i\in[j+1]$ the \emph{active labels} are those in $J_{<i}$. To use only labels released after $s$ in the report at $s$, we scan rows in decreasing time order. In increasing order, place a \emph{release event} for each potential label $x$ just before the first row $u\ge r_x$, omitting $x$ if no such row exists. Break ties consistently. The reverse scan thus processes row $u$ before adding active labels released at $u$.

For each band build a \emph{release tree} over its ordered rows and events. Give each event its own leaf and partition each run of rows into one or more leaves. Internal nodes group consecutive leaves. Use the same tree for all target block columns, including events for labels that are active only in later columns.

In our application, $N$ is the number of grid points, $\nu=P$ is the side length of the matrix blocks, and $T=n$ bounds the number of paid edges in a path. We state the lemma for general $T$, since a smaller bound can improve the running time.

\begin{lemma}[Column scan]\label[lemma]{lem:scan}
Under the product assumption of \cref{thm:main}, write $a=\alpha-2$. Let $N$ bound both the number of vertices and the number of potential labels. Let $\nu\in[N]$ be the side length of the square blocks used for matrix multiplication. For $g\ge2$, suppose each release tree has degree at most $g$ and $O(gN/\nu)$ leaves. Let $r\ge1$ bound the number of bands and the depths of the trees.

Let $T\in[N]$. For a new block column (a band or a terminal matrix) of width at most $w$, where $\nu\le w\le N$, we can compute the corresponding action and reports and prepare for later block columns (\cref{sec:prep}) in time
\begin{equation}\label{eq:budget}
 \OT\!\left(\HH\, gN^2\nu^{a-1}w\right)
 \qquad\text{where}\qquad
 \HH=\big(c_0 r\log(2T)\big)^{O(r)},
\end{equation}
with $c_0$ an absolute constant. The suppressed logarithms in $N$ have fixed exponents.

Each answer is at least the best score among paths with at most $T$ paid edges. Every finite answer is attained by a valid path, possibly longer. Thus the answers are exact whenever $T$ is at least the number of potential labels.
\end{lemma}

\begin{proof}[Proof of the time bound in \cref{thm:main}]
In the deadline tree, supply $B_{\cdot i}$ and the classes below $i$ on entry to group $i$. All descendants reuse this calculation. When the group returns, its parent supplies $J_i$ and takes as $Z$ the identity columns in $E_i$, or the column at $D_i$ if $E_i$ is empty. By \cref{lem:report} the reports give the required columns on rows through $D_i$. All later rows have value $-\infty$ there. Together with the child's strip this supplies the column at $F_i$ even when $F_i=D_i$. The parent can thus complete its update as in Section~\ref{sec:deadline-tree}. Induction over the tree gives $W_{[n]}$ at the artificial parent.

To sum the work over the deadline tree, take $\nu=P$ and $T=n$ in \cref{lem:scan}. In each band use one leaf per event and one per nonempty intervening run of rows, giving $O(n)=O(N/\nu)$ leaves. We can take $r=O(1+\log_g n)$. When entering and leaving group $i$, take $w=\min\{N,P+F_{i-1}-D_{i-1}\}$, allowing $P$ in addition to the width of the parent's strip. At each depth the $P$ terms sum to at most $nP\le N$ when we enter the groups and to at most the same amount when we leave them. The parent strips are disjoint because their groups are consecutive in deadline order, and each strip is counted for at most $g$ children. Over all $O(r)$ depths the values of $w$ thus sum to $O(rgN)$. Copying strips also fits \eqref{eq:budget}. The total is
\[
 \OT\!\left(\HH\, rg^2N^3P^{a-1}\right)
 =\OT\!\left(\HH\, rg^2 n^3 P^{2+a}\right).
\]
A larger $g$ makes the tree shallower, reducing the exponent $O(r)$ in $\HH$, but increases the factor $g^2$. We balance these two effects by taking $g=2^{\lceil\sqrt{\lambda_1 \lambda_2}\rceil}$, where $\lambda_1=\lceil L\rceil$ and $\lambda_2=\lceil\log(2\lambda_1)\rceil$. Then $r=O(1+\sqrt{L/\log(2L)})$ and $\log(\HH rg^2)=O(\sqrt{L\log(2L)})$. These estimates give the bound in \cref{thm:main}. We recover the schedule in \cref{sec:recovery}.
\end{proof}

\section{Scanning a band of release dates}\label{sec:scan}

We now turn to the proof of \cref{lem:scan}. The main difficulty is that each row may require a different set of labels. These sets are nested, however, so we can reuse the work done for one row when processing the next.

We scan the rows in decreasing order of start time, restricting each list to the classes used in the action. Since row $s$ needs exactly the labels released after $s$, we process each release event after its row. The following lemma shows how to incorporate earlier releases into the action already computed for later ones. See \cref{tab:notation} for notation.

We first use labels from $H$ to pay for edges and compress the resulting paths into single entries of $\V^H(B)$. We then use labels from $A$ to pay for edges in this new matrix.

\begin{samepage}
\begin{lemma}[Substitution]\label[lemma]{lem:sub}
Let $A$ and $H$ be disjoint lists of labels. Suppose every label of $A$ passes the release test wherever any label of $H$ passes it. Then
\[
 \V^{A\cup H}(B)=\V^A\big(\V^H(B)\big).
\]
The identity also holds on a suffix of the vertices when the hypothesis is valid there.
\end{lemma}
\end{samepage}

\begin{proof}
Along a path, exchange an $H$ label with a subsequent $A$ label whenever the class of the $H$ label permits it to pay for the later edge. The $A$ label passes at the earlier source by hypothesis, and the class requirement there is weakly lower. The $H$ label passes at the later source. Each exchange decreases the number of pairs with an $H$ label before an $A$ label.

At termination, immediately before an $A$ edge into band $k$, the consecutive run of $H$ edges uses only classes below $k$. From a starting band $h$, this run and the gap score of the $A$ edge give a term of $\V^H(B)_{hk}$. Put the $A$ label on this compressed edge. If the run is nonempty, the $A$ label moves to its first vertex. An $H$ label passed the release test there, so the $A$ label does as well. The final run of $H$ edges and the final entry compress in the same way.

Conversely, expand each block and assign its $A$ label, if present, to the last edge of the expansion. Its source can only move later. The $H$ labels in a block from band $h$ to band $k$ have classes in $[h,k)$. These intervals are disjoint across consecutive blocks, including the final block, so expansion never reuses a label. Both transformations preserve the total score and apply on any suffix, since all edges go forward.
\end{proof}

\begin{table}[htbp]
\centering\small
\setlength{\belowcaptionskip}{6pt}
\caption{Notation for the column scan and successive quotas.}\label{tab:notation}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Symbol & Meaning & Defined in\\
\midrule
$D_i$ & First deadline in group $i$ & \cref{sec:deadline-tree}\\
$E_i,\ J_i$ & Band of time points and corresponding class of jobs, $i\in[j]$ & \cref{sec:strict-reports}\\
$c_x$ & Class of job $x$ & \cref{sec:strict-reports}\\
$B_{hi}$ & Saved block with rows in $E_h$ and columns in $E_i$ & \cref{sec:strict-reports}\\
$\V^A(B)$ & Best path scores using labels from $A$ on the paid edges & \cref{sec:path-reports}\\
$\nu$ & Side length of the square blocks in matrix products & \cref{lem:scan}\\
\addlinespace
$\tau$ & Target block column, $2\le\tau\le j+1$, with $j+1$ terminal & \cref{sec:higher-bands}\\
$b$ & Index of the band currently being scanned & \cref{sec:higher-bands}\\
$C$ & Blocks after processing the releases in bands above $b$ & \cref{sec:higher-bands}\\
$X,\ Y$ & Rows after the child within its parent, and after the parent & \cref{sec:suffixes}\\
$H_X,\ H_Y$ & Release events in the two parts of the suffix & \cref{sec:suffixes}\\
$U$ & State after applying $H=H_X\cup H_Y$ to $C$ & \cref{sec:suffixes}\\
$R,\ A$ & Starting rows and pending labels of a request & \cref{sec:suffixes}\\
\addlinespace
$\delta$ & Sampling scale, a power of two & \cref{lem:hit}\\
$S_\delta$ & Sample vertices for lengths $\delta$ to $2\delta-1$, also zero if $\delta=1$ & \cref{lem:hit}\\
$\Gamma_A(q)$ & Total weight of the $q$ heaviest labels in $A$ & \cref{sec:sampling}\\
$\Delta$ & Diagonal block $B_{bb}$ of the current band & \cref{sec:forward}\\
$L_s,\ M_t$ & Columns and rows paired at a sample, $s+t$ placeholders unpaid & \cref{sec:split}\\
$\Phi_{A_0}$ & Columns after pricing the unpaid placeholders from $A_0$ & \cref{sec:unpaid}\\
$K_Q$ & Rows combining $Q$ placeholders across a band boundary & \cref{sec:crossing}\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Processing releases in higher bands}\label{sec:higher-bands}

We call bands with larger indices \emph{higher bands}. They contain later time points and are processed first in the reverse scan.

For target block column $\tau$, we process bands in decreasing order from $\tau-1$ to $1$, reusing the earlier block columns. Before processing band $b$, let $C$ be the action on $B$ of the labels released in bands $b+1,\ldots,\tau-1$. These labels cannot pay for a first edge from $b$, so $C_{bi}=B_{bi}$. Reports in higher bands are already final, since they exclude all releases in band $b$ or earlier.

Every label released in band $b$ passes the release test throughout the higher bands. By \cref{lem:sub} we can therefore apply the events of $b$ directly to $C$, even though some labels pass on only part of $b$. On the higher bands their action is homogeneous. We store the list of events processed so far and compute products with the rows of the higher bands only when needed.

\subsection{Saved suffixes}\label{sec:suffixes}

For each target block column, we traverse the release tree of $b$ from right to left. We call the processing of a node during this traversal a \emph{visit}. When entering a child the relevant part of the order has the form
\[
 \underbrace{\cdots\quad \text{child}\quad X}_{\text{parent}}\quad Y .
\]
Here $X$ is the suffix of siblings after the child and $Y$ is everything after the parent, within band $b$. We also use $X$ and $Y$ for their sets of rows and write $S=X\cup Y$. The event lists $H_X$ and $H_Y$ together form the \emph{prior list} $H=H_X\cup H_Y$ of labels already processed. The state at the child is
\[
 U=\V^H(C).
\]
We store the rows of $U$ on $X$ explicitly, including the block columns before $\tau$. The parent's suffix is $Y$, so its saved state is $\V^{H_Y}(C)$. Applying $H_X$ to this state gives the rows of $U$ on $Y$ by \cref{lem:sub}.

To update rows and compute reports we use a \emph{request} consisting of a matrix $R$ and a pending list $A$ disjoint from $H$. Each row of $R$ gives the scores for reaching the vertices of $S$. Every label in $A$ passes the release test throughout $S$ and at every later vertex. The request asks for the best continuation to each column of the target block, including the starting scores,
\begin{equation}\label{eq:request}
 R\,\V^A(U)_{b\tau}(S,\cdot).
\end{equation}
\phantomsection\label{loc:traversal-rules}The traversal issues these requests as follows.

\begin{itemize}
\item After finishing a child, we update the rows of $X$ by the child's \emph{exit request} $(R,A)$. Here $R$ selects the rows of $X$ and $A$ consists of the child's events. By substitution, the answer incorporates these events into $X$. The child's own rows are already up to date. After the last child, the rows of the whole parent are therefore explicit.
\item On a leaf of rows $I$, the rows themselves still have their initial values $B_{b\tau}(I,\cdot)$, since no job released later can pay for an edge from $I$. The report is the maximum over three cases, according to where the mandatory gap ends. A gap ending within the leaf contributes $B_{bb}(I,I) B_{b\tau}(I,\cdot)$. For a gap ending in $S$, we evaluate \eqref{eq:request} with $R=B_{bb}(I,S)$ and $A$ empty. If the root is itself a leaf, then $S$ is empty. For each higher band $h<\tau$, we multiply $B_{bh}(I,\cdot)$ by the homogeneous action of $H_{[h,\tau)}$ on $C$ from $h$ to $\tau$.
\item An event leaf returns no rows, but contributes its label to every enclosing list, even in a subtree with no rows.
\end{itemize}

To see the traversal invariant, start at the rightmost child with $X$ empty. After the child returns, we apply its events to the rows on $X$, so adjoining the child's own rows gives the saved suffix for the next child. The leaf rule supplies the base of this induction. Since we visit a row before the events tied with it, its report excludes jobs released at that row. At the root the rows of the final action corresponding to band $b$ are explicit. For the remaining rows take homogeneous actions on $C$ with identity starting rows and the list of all events in $b$. We next show how to evaluate the requests, including the homogeneous ones.

\section{Answering requests}\label{sec:requests}

To answer a request we must combine paths of many lengths with the weights of the labels that pay for them. By splitting paths at selected vertices, we can reuse the same continuation scores for different starting rows $R$ and pending lists $A$. We first show how to choose a small set of such vertices, then how to maximize over the number of labels used.

\subsection{Sampling paths and choosing labels}\label{sec:sampling}

\begin{lemma}[Sample vertices]\label[lemma]{lem:hit}
Let $G$ be a directed acyclic graph with real edge weights and vertices $1,\ldots,m$ numbered in topological order. Let $T\ge 1$ be an integer. For each power of two $\delta\le T$ (a \emph{dyadic scale}), one can choose a set $S_\delta$ of $O(m\log(2m)/\delta)$ vertices such that, for every pair of endpoints and every feasible length $k\in[\delta,2\delta)$, some maximum-score path of exactly $k$ edges visits $S_\delta$. At scale one include paths of length zero. For any interval $I$ of vertices, the sets $S_\delta\cap I$ give the same guarantee in the subgraph induced by $I$.
\end{lemma}

\begin{proof}
Let $\Delta$ be the weighted adjacency matrix of $G$, with $\Delta_{uv}$ equal to the weight of the edge $u\to v$ if it exists and $-\infty$ otherwise. We use the greedy path hitting idea of Zwick~\cite{zwick}, here for prescribed lengths. Compute the dyadic powers of $\Delta$ by squaring with attaining indices. Start with all vertices at scale one. From each vertex of $S_\delta$, recover one optimum path of length $\delta$ to every feasible end. Their total length is at most $m|S_\delta|\delta=O(m^2\log(2m))$. Repeatedly take a vertex on the most paths still uncovered and discard the paths it covers. Each path has $\delta+1$ distinct vertices, so each choice covers at least the fraction $(\delta+1)/m$ of the remaining paths when any exist. This coverage guarantee gives the required size bound for $S_{2\delta}$. Recovery by the squaring indices and the total size of the incidence lists cost $\OT(m^2)$ per scale. Decrementing counts on deletion and even scanning all vertices for each choice fits the same bound.

We prove the sampling property by induction on the scale. It holds at scale one since $S_1$ contains every vertex. Assume it holds for $S_\delta$ and consider an optimal path of length $k\in[2\delta,4\delta)$. By the induction hypothesis, we can replace its first $\delta$ steps by an optimum through $S_\delta$. From that visit replace the next $\delta$ steps by the recovered path between their endpoints. The new optimum hits $S_{2\delta}$. Since the vertices are numbered in topological order, every path between two vertices of $I$ stays in $I$.
\end{proof}

Extend the dyadic powers through $4rT$ by squaring. At each scale we need the columns $\Delta^s(\cdot,S_\delta)$ and rows $\Delta^t(S_\delta,\cdot)$ for lengths from zero through $4r\delta$. The factor $4r$ anticipates two bounds derived below. The initial path segment has length $e<4r\delta$ when we split it at a sample (\cref{sec:split}), and changing the sample requires indices $\sigma<4r\delta'$ at the new scale $\delta'$ (\cref{sec:choose}).

Stack the columns horizontally and the rows vertically. Given lengths $0,\ldots,q-1$, multiply the column stack on the left and the row stack on the right by $\Delta^q$ to obtain lengths $q,\ldots,2q-1$. Each iteration doubles the number of available lengths. Thus $O(\log(2r\delta))$ matrix products suffice to construct both stacks at scale $\delta$. Both dimensions of each stack are $\OT(rm)$. Use $\Delta^0=\id$.

For a list $A$, let $\Gamma_A(q)$ be the total weight of its $q$ heaviest labels. Set $\Gamma_A(0)=0$ and $\Gamma_A(q)=-\infty$ for $q<0$ or $q>|A|$. We will need many shifts of this function.

\begin{lemma}[Pricing]\label[lemma]{lem:price}
Given the values of $\Gamma_A$ and any $l_0,\ldots,l_m\in\mathbb R\cup\{-\infty\}$, we can compute all maxima
\[
 \max_{0\le s\le m}\{l_s+\Gamma_A(s+t)\},\qquad -m\le t\le m,
\]
in $O((m+1)\log(2m+2))$ time.
\end{lemma}

\begin{proof}
Consider the maxima in order of decreasing $t$, from $m$ to $-m$. The feasible indices $s$ lie in $[-t,|A|-t]$. Both endpoints of this interval are nondecreasing as $t$ decreases. In one pass we maintain a pointer to the first $s\ge -t$ with finite $l_s$. If none exists or if $s>|A|-t$, the maximum is $-\infty$.

For the remaining values of $t$, the least maximizing index is nondecreasing in this order. Indeed, suppose $t_1>t_2$ have least maximizing indices $s_1>s_2$. Swapping the indices preserves feasibility. Since the increments of $\Gamma_A$ are nonincreasing, the swap cannot decrease the sum of the two scores. Both scores must therefore remain optimal, contradicting the minimality of $s_1$.

We first scan the candidate range for the middle value of $t$. Its least maximizing index bounds the candidates from above for the preceding values of $t$ and from below for the following ones. We recurse on both halves. At each depth the ranges overlap only at their splitting indices.
\end{proof}

\subsection{When to reuse the parent's state}\label{sec:forward}

Consider the request $(R,A)$ in \eqref{eq:request}, with $\Delta=B_{bb}$. For a path starting at a vertex of $S$, let $e$ be the number of initial paid steps that stay in band $b$, before the first paid entrance into a higher band or the final entry. Recall that $U=\V^H(C)$ is the state saved on entry to the current child. Applying the prior list $H$ leaves the diagonal block unchanged, so all $e$ steps use $U_{bb}=B_{bb}=\Delta$. All pending labels pass the release test throughout the suffix. We may therefore permute the labels assigned to these steps.

Let $q$ count how many of these $e$ steps start in $X$, including the step from $X$ into $Y$ if there is one. In the first two cases below we can reuse the parent's saved state on $Y$. In the last two we split the path at a sample in $X$, as described in \cref{sec:split}.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Initial part of the path & Condition & Action\\
\midrule
Starts in $Y$ & $q=0$ & Forward to the parent\\
Crosses from $X$ to $Y$ & $e\ge 2rq$ & Forward to the parent\\
\addlinespace
Crosses from $X$ to $Y$ & $e<2rq$ & Split at a sample in $X$\\
Ends in $X$ & $q=e$ & Split at a sample in $X$\\
\bottomrule
\end{tabular}
\end{center}

If the path starts in $Y$, we forward $R(\cdot,Y)$ to the parent's saved state with pending list $A\cup H_X$.

Now suppose the initial part crosses from $X$ to $Y$ and $e\ge 2rq$. Since at most $r$ classes pay for the $e$ steps, the pigeonhole principle gives a class that pays for at least $2q$ of them. Let $Q$ be the smallest power of two at least $q$. Since $q\le Q<2q\le e$, this class can pay for the first $Q$ steps, after which the path has reached $Y$.

We may always take the heaviest available labels of a class. If a heavier label is unused, substitute it for a lighter one. If it is used later on the path, exchange the two labels. Both have the same class and pass the release test throughout the suffix.

Remove the $Q$ heaviest available labels of the chosen class from $A$, leaving $A'$. Forward
\[
 R \Delta^Q(\cdot,Y) \quad\text{with pending list}\quad A'\cup H_X
\]
to the parent's saved state and record the weight of the chosen labels separately. Extend $R$ by $-\infty$ outside $S$ when using a full power.

For $q=0$ put $Q=0$ and $A'=A$. After these $Q$ steps the path stays in $Y$ or higher bands, and every label in $H_X$ passes the release test there. By \cref{lem:sub}, applying $A'$ to $U$ on $Y$ is equivalent to applying $A'\cup H_X$ to the parent's state $\V^{H_Y}(C)$ there. Conversely, any such continuation after the first $Q$ paid steps is valid. Try zero and every single-class dyadic quota through $T$. If $X$ is empty, we forward the request only for $Q=0$, still merging $H_X$. If $Y$ is empty, we never forward the request.

\subsection{Splitting a path at a sample}\label{sec:split}

If the initial part ends in $Y$ and we cannot forward the request, then $0<q\le e<2rq$. Sample its $q-1$ internal steps in $X$ at the scale $\delta$ of \cref{lem:hit}. Then $q\le2\delta$ and $e<4r\delta$. For a path ending this part in $X$, sample all $e$ steps in the same way, allowing length zero. We may replace the sampled segment by an optimal one of the same length between the same endpoints, since all its labels pass the release tests.

At a sample $v\in S_\delta\cap X$, $L_s$ scores paths reaching $v$ after $s$ steps in the starting band. The row $M_t$ scores continuations taking another $t$ steps in that band followed by an entry in block column $i$. For each scale prepare
\begin{align}
 L_s(\cdot,v)&=R(\cdot,X) \Delta^s(X,v), &&0\le s<2\delta,\label{eq:left}\\
 M_t(v,i)&=\Delta^t(v,X) U_{bi}(X,\cdot)
       \oplus \Delta^t(v,Y) U_{bi}(Y,\cdot), &&0\le t\le4r\delta,\quad b<i\le\tau.
 \label{eq:raw}
\end{align}
Here $\Delta^t(v,Y)$ restricts the endpoints of a full power. We call the first term of \eqref{eq:raw} \emph{explicit}, since it uses the stored rows on $X$, and the second \emph{implicit}, since it uses the parent's saved state on $Y$. We evaluate the implicit term by a request with starting rows $\Delta^t(v,Y)$, pending list \emph{only} $H_X$ and target $i$. Only classes below $i$ act in this request. The \emph{raw rows} $M_t(v,i)$ are independent of $R$ and $A$, so we compute them once per visit to a release-tree node.

A homogeneous request $R\V^A(C)_{b\tau}$ on fixed blocks starts directly with \eqref{eq:left}--\eqref{eq:raw}, taking the entire starting band as $X$, with $Y,H$ empty and $U=C$. The same initialization applies to requests starting in any higher band.

\section{Successive quotas}\label{sec:quotas}

We now turn to the problem of assigning labels to the placeholders of a path. As the path enters higher bands, fewer classes remain eligible. A label that can fill a placeholder now may therefore be more valuable later.

All pending labels pass the release test throughout the suffix, so labels of the same class are interchangeable as far as eligibility is concerned. Once we decide how many labels of a class to use, we can take the heaviest ones. We call this number a \emph{quota}. The challenge is to avoid enumerating all possible combinations of quotas. We do so by settling quotas successively as the path advances. For the placeholders that remain unpaid, we need only keep track of their number.

\subsection{Counting unpaid placeholders}\label{sec:unpaid}

Fix a scale $\delta$ and a sample vertex $v$, which we omit where clear. Initially the $s+t$ steps in \eqref{eq:left} and \eqref{eq:raw} need labels. The row $M_t(i)$ also includes an entry in block column $i$. This entry needs no label if $i=\tau$ and needs its own label if we enter band $i<\tau$.

We maintain the following invariant. For each pairing of $L_s$ and $M_t(i)$ with $s+t\ge0$, exactly $s+t$ placeholders before the entry in block column $i$ remain unpaid, and \emph{any} remaining label in $A$ can pay for any of them. The entry itself is not included in this count. We consider only targets $i$ beyond the last band reached. We keep the ranges
\[
 0\le s\le 4r\delta,\qquad -4r\delta\le t\le 4r\delta,
\]
filling unspecified entries with $-\infty$. Although \eqref{eq:left} only requires $s<2\delta$, the larger range accommodates the new left index $\sigma$ after a change of sample in \eqref{eq:switch}. The index $t$ becomes negative when a quota also pays for placeholders to the left of the sample.

For $A_0\subseteq A$, the best weight obtained by filling the unpaid placeholders from $A_0$ is $\Gamma_{A_0}(s+t)$. Maximizing over $s$ gives the \emph{priced columns}
\[
 \Phi_{A_0}(\cdot,v,t)=\max_s\big\{L_s(\cdot,v)+\Gamma_{A_0}(s+t)\big\}.
\]
By \cref{lem:price} the time per row is nearly linear in the number of indices. To finish the path without entering another band, use the product
\begin{equation}\label{eq:finish}
 \Phi_A\, M(\tau),
\end{equation}
stacking columns and rows over the common index $(v,t)$. The definition of $\Gamma_A$ excludes negative counts and counts exceeding $|A|$.

\subsection{Crossing a band boundary}\label{sec:crossing}

We now consider paths that enter another band before reaching the target. Suppose a paid edge enters band $h<\tau$, possibly skipping intermediate bands. We count only placeholders to be filled from $A$, since other lists already pay for the edges internal to the blocks of $U$.

\emph{We count each placeholder in the band where its edge ends.}

We call the placeholders still unpaid just before the entrance into $h$ \emph{old} and those counted in $h$, including the entrance itself, \emph{new}.

Every new placeholder requires a label of class at least $h$. Such labels can also fill old placeholders. A quota of size $Q>0$ may therefore cover $\beta$ old placeholders, the entrance into $h$ and $Q-1-\beta$ steps within $h$. Maximizing over these splits gives
\begin{equation}\label{eq:cross}
 K_Q(t)=\bigoplus_{\beta=0}^{Q-1} M_{t+\beta}(h) B_{hh}^{Q-1-\beta}.
\end{equation}
Paying for $\beta$ old placeholders reduces the right index from $t+\beta$ to $t$. For example, starting with indices $s=2$ and $t=1$, paying for three old placeholders changes $t$ to $-2$, leaving $s+t=0$ unpaid placeholders. Splitting the sum for $K_{p+q}$ at $\beta=p$ gives
\begin{equation}\label{eq:double}
 K_{p+q}(t)=K_p(t) B_{hh}^q \oplus K_q(t+p).
\end{equation}
All shifts read equal or larger indices, so rows above the stored range have value $-\infty$ throughout. Starting with $K_1(t)=M_t(h)$, dyadic doubling and binary decomposition require only $O(\log(2Q))$ products for any one $Q$, reusing the dyadic results. To obtain $K_m$ for a given $m\ge 2$, apply \eqref{eq:double} with $q$ the largest power of two strictly below $m$ and $p=m-q$. Thus only dyadic powers of $B_{hh}$ are needed.

\subsection{Choosing the quotas}\label{sec:choose}

To see which quotas suffice, fix an optimal path and its assignment of labels. Let $d\ge1$ count the new placeholders and let $f$ count the old placeholders filled by labels of class at least $h$. Among these $f+d$ labels let $m_c$ count those of class $c$. We may permute the labels among these placeholders.

The algorithm does not know $d$, $f$ or the $m_c$. It tries the choices below and takes the maximum. The class counts and the type of request tell us which case preserves the chosen path.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Condition & Request & Choice & Continuation\\
\midrule
Some $m_c\ge 2d$ & Either & Class $c$, quota $Q$ & Same sample \eqref{eq:whole}\\
All $m_c<2d$ & Release tree & Quota vector $(q_c)$ & Merged lists \eqref{eq:merge}\\
All $m_c<2d$ & Homogeneous & Scale $\delta'$ & New sample \eqref{eq:switch}--\eqref{eq:switchraw}\\
\bottomrule
\end{tabular}
\end{center}

The key to the running time is that each sequence of choices requires at most one \emph{vector} of quotas. If some $m_c\ge 2d$, a single dyadic quota from class $c$ can pay for the whole band. Otherwise, summing $m_c<2d$ over at most $r$ classes gives $f+d<2rd$. For a request from the release tree, we use this bound to limit the number of quota vectors by rounding the class counts. We then merge the pending and prior lists. The resulting request is homogeneous. For a homogeneous request, the same bound lets us carry the unpaid placeholders to a new sample and continue with a single list. Thus no higher band requires another merge.

\paragraph{One class pays for the whole band.}
Suppose $m_c\ge2d$ for some class $c$. Let $Q$ be the smallest power of two at least $d$. Since $d\le Q<2d\le m_c$, the $Q$ heaviest available labels of that class can pay for all of $h$ and $\beta=Q-d$ old placeholders. Keep $L$ unchanged and replace the raw rows by
\begin{equation}\label{eq:whole}
 M'_t(i)=K_Q(t)\, U_{hi},\qquad i>h.
\end{equation}
Remove these labels and keep their gain outside the product. Try every dyadic $Q\le T$ and class $c\ge h$. Lower classes remain available for old placeholders.

For any split in \eqref{eq:cross}, a term reading $M_{t+\beta}$ had $s+t+\beta$ old placeholders. Paying for $\beta$ of them leaves $s+t$, as required. As in \cref{sec:forward}, exchanges within a class justify taking its heaviest available labels.

When $U=\V^H(C)$ includes a prior list $H$ (\cref{sec:suffixes}, page~\pageref{sec:suffixes}), compute \eqref{eq:whole} by a homogeneous request on $C$ with starting rows $K_Q$ and list $H_{[h,i)}$. Otherwise use $C_{hi}$ directly. Continue with \eqref{eq:finish} or enter a higher band.

For the remaining two cases suppose $m_c<2d$ for every class $c$.

\paragraph{Merging two lists.}
When all $m_c<2d$, we use this case for every request from the release tree, even if its prior list $H$ is empty. We choose quotas covering all $f$ old placeholders assigned to higher classes and at least the entrance into $h$. To see that few quota choices suffice, let $\ell$ be the largest power of two at most $d/r$, or $1$ if $d/r<1$. Round down in each class,
\[
 q_c=\ell\lfloor m_c/\ell\rfloor,\qquad Q=\sum_{c\ge h} q_c .
\]
The loss is strictly less than $d$ in total, since rounding is exact for $\ell=1$ and otherwise loses less than $\ell\le d/r$ per class. Thus
\[
 f<Q\le f+d.
\]
Since $m_c<2d$ and $\ell>d/(2r)$, we have $q_c/\ell\in\{0,\ldots,4r\}$. Try all such vectors with a common dyadic $\ell\le T$ and $1\le Q\le T$.

Use the $q_c$ heaviest available labels of each class. Set them aside with their gain and let $A'$ be the remaining labels of $A_{\ge h}$. Form the starting rows
\begin{equation}\label{eq:merge}
 R_h=\Phi_{A_{<h}}\,K_Q ,
\end{equation}
with the same stacking convention as in \eqref{eq:finish}. Continue from $h$ by a homogeneous request on $C$ with starting rows $R_h$ and list
\[
 A'\cup H_{[h,\tau)}.
\]

For example, suppose each of three higher classes supplies two labels for three old and three new placeholders. Then $d=f=3$ and $m_c=2<2d$ for each of the three classes. The vector $(2,2,2)$ covers all six placeholders, but no class alone covers the three new ones.

For the chosen path take $\beta=f$ in \eqref{eq:cross}. The quota takes $Q-f$ placeholders in $h$, and the price in \eqref{eq:merge} covers exactly the old placeholders assigned to lower classes. No label of class below $h$ can be used later, so we may take the heaviest ones. For any other split in \eqref{eq:cross}, the price covers $s+t$ old placeholders and the quota covers the other $\beta$ and the $Q-\beta$ placeholders in $h$. Since $Q-\beta\ge 1$, the quota pays for the entrance into $h$. All prior-list blocks used on the way \emph{into} $h$ use only classes below $h$. All labels in both remaining lists pass the release test throughout the rest of the path. Substitution proves that their merged action is exact.

\paragraph{Changing the sample.}
A homogeneous request has no prior list ($H=\emptyset$). Any label in $A_{\ge h}$ can fill both old and new placeholders. We therefore carry the old placeholders left for classes of index at least $h$ to the next sample and count them together with the new ones.

Sample the $d-1$ internal steps of $h$ at scale $\delta'$ using \cref{lem:hit} on $B_{hh}$. Let $z$ be the new sample, $s'$ the number of internal steps before it and $t'$ the number after it. Then
\[
 \sigma=f+1+s'\le f+d<2rd\le4r\delta'.
\]
At this new scale use
\begin{align}
 L'_\sigma(\cdot,z)&=\Phi_{A_{<h}}\,K_\sigma(\cdot,z),
                 &&1\le \sigma\le4r\delta',\label{eq:switch}\\
 M'_{t'}(z,i)&=B_{hh}^{t'}(z,\cdot)\,C_{hi},
                 &&0\le t'<2\delta',\quad i>h.\label{eq:switchraw}
\end{align}
Keep all labels of $A_{\ge h}$ available. Continue from sample $z$ in band $h$ with indices $\sigma,t'$.

For the chosen path take $\beta=f$ in \eqref{eq:switch}. The price uses precisely its lower-class count and $K_\sigma$ reaches $z$. In any finite term the old right index is $t+\beta$. The price pays for $s+t\ge0$ of the $s+t+\beta$ old placeholders. There remain $\beta$ old and $\sigma-\beta$ new placeholders through $z$, hence $\sigma+t'$ through the new diagonal segment. Any remaining label can fill any of them, so we can combine all splits for fixed $\sigma,z$.

We can compute all the products in \eqref{eq:switch} together because we need $K_\sigma$ only at the sampled columns $z\in S_{\delta'}$. Prepare full $K_p$ for dyadic $p$ by \eqref{eq:double}. Given the sampled columns through $p$, use that equation for $1\le q\le p$, stacking all the columns
\[
 B_{hh}^q(\cdot,S_{\delta'})
\]
in one product with $K_p$. The second term just reads earlier sampled columns at shifted indices. Each step doubles the range of available indices. Stop on covering $4r\delta'$. Up to logarithms the stack has width $O(r|E_h|)$, by the size of $S_{\delta'}$. The same width suffices for the single product in \eqref{eq:switch} over all $\sigma,z$.

\paragraph{Correctness.}
All three cases advance to a higher band. Forwarding a request or evaluating the implicit term of \eqref{eq:raw} takes us up one level in the release tree. The recursion therefore terminates. The cases cover an optimal path and give a feasible assignment for every finite term in \eqref{eq:finish}. Even when $t<0$, the unpaid count $s+t$ must be nonnegative. Tracing a whole-band step backwards adds $\beta$ to that count, so the count was nonnegative before the step as well. Both other cases check the lower-class count before adding new placeholders.

To prove the guarantee in \cref{lem:scan}, fix a path with at most $T$ paid edges. Every quota it requires is at most $T$, every sampled segment has length at most $T$ and every constituent action uses at most $T$ labels. A constituent path can be replaced by a better, longer one offered by the calculation. Its supply of labels is separate from the caller's, by the class intervals in substitution and the disjointness of the pending and prior lists. The replacement therefore preserves feasibility.

\section{Running time of the column scan}\label{sec:cost}

It remains to prove the time bound in \cref{lem:scan} for a new block column of width at most $w$. Many requests with different lists can reach the same node of the release tree. Each brings its own starting rows $R$, but all share the raw rows $M_t$ computed at that visit. We count these two kinds of rows separately.

\subsection{Preparing a column for later use}\label{sec:prep}

Recall from \cref{sec:tree} that all descendants of group $i$ in the deadline tree reuse the calculation for block column $i$. The class $J_i$, however, depends on which child the path takes next. We must therefore prepare the column in a way that works for every subsequent choice of classes.

We retain the states of each release-tree traversal and distinguish the choices made along the way. A \emph{history} records each decision to forward a request to the parent and each choice of scale, band, quota size and class. Individual vertices, starting rows, lengths in a stack and label indices are matrix indices or data, outside the history.

For each block column $i$ and starting band $b<i$, we first compute the action $C$ of the labels released in bands $b+1,\ldots,i-1$. At each nonroot node of the release tree the rows on $X$ are explicit. For the rows on $Y$ we use the parent's saved state. Thus we can evaluate \eqref{eq:raw} at $i$ when needed and store the result for all its callers. All homogeneous requests on the higher bands use the same fixed blocks $C$ for this starting band $b$. For $i\in[j]$, after processing block column $i$ as a terminal matrix, we use $B_{ii}$ to prepare the steps into band $i$.

The following four rules ensure that no stored matrix depends on a class that is not yet known.
\begin{enumerate}
\item We fix the release trees, powers, scales and length ranges in advance. The trees include positions for events whose labels are not yet active. The starting rows for an exit request or a mandatory first edge are known once their columns arrive. Forwarding a request only restricts its rows or multiplies them by a specified power. We keep the quota gain separate.
\item To allow for classes not yet fixed, we enumerate the possible quota sizes and class indices $c\in[r]$ and keep their histories separate. For each class we can record the operations on its list independently of the other classes. These operations take groups of events, delete the heaviest labels and unite disjoint lists. We defer availability tests and gains until the class becomes known, then replay its operations in order.
\item A step entering $h$ uses $M(h)$ and $B_{hh}$. In \eqref{eq:merge} and \eqref{eq:switch} the price uses only classes strictly below $h$, already fixed, including all their earlier debits. The new starting rows are independent of every higher class. In \eqref{eq:whole} we save $K_Q$ at $h$ and continue it to each subsequent $i$ as that column arrives.
\item Calls made \emph{inside} \eqref{eq:raw} and \eqref{eq:whole} for column $i$ have their own target $i$ and use only classes below it. We resolve each call fully before using its answer. For any target $i$, we discard histories that use unavailable labels or classes $c\ge i$. We then add the outstanding gains to the surviving histories before taking the maximum.
\end{enumerate}

Thus specifying further classes never changes a stored matrix. Keeping histories separate prevents a choice of unavailable labels from affecting the maximum for another history.

\subsection{Counting histories and rows}\label{sec:heights}

We can forward a request at most $r$ times. Each time we have $O(r\log(2T))$ choices, including $Q=0$. The initial sample requires one choice of scale. At most $r$ advances through bands choose a band and a single-class dyadic quota or a scale for a new sample. For the vector of quotas used in a merge there are at most
\[
 (4r+1)^r(1+\log T)
\]
choices. Since we choose this vector at most once per history, multiplying these bounds gives at most
\[
 \HH=\big(c_0 r\log(2T)\big)^{O(r)}
\]
distinct histories, as required by \cref{lem:scan}. A fixed power of this bound is still of the same form.

A product of height $l$, inner dimension at most $N$ and width at most $w$ costs
\begin{equation}\label{eq:tiles}
 \OT\big((l+\nu) N\nu^{a-1}w\big).
\end{equation}
Indeed, tiling each dimension at side $\nu$ gives $O((l/\nu+1)(N/\nu)(w/\nu))$ products, each costing $\OT(\nu^{2+a})$, including padding and combining partial results.

To obtain \eqref{eq:budget} it thus suffices to bound the total height per history by $\OT(gN)$ and the number of stacks by $O(gN/\nu)$, up to polynomial factors in $r$ and polylogarithmic factors in $N$.

We count the starting rows contributed by the requests issued during the traversal of the release tree (\cref{sec:suffixes}, page~\pageref{loc:traversal-rules}). Consider first a band $b$ of size $m$. At a given depth a parent's row count is used at most $g$ times, once per child. The starting rows of the exit requests therefore have total height at most $gm$. The leaves supply altogether $m$ rows for mandatory gaps, and final identity rows over higher bands have total height at most $N$.

The raw rows at a release-tree node include the powers forwarded to its parent for the implicit term of \eqref{eq:raw}. At scale $\delta$ the number of rows, including the full signed range, is at most
\[
 (8r\delta+1)|S_\delta\cap X|.
\]
Use the \emph{same} sample set for the whole band. At one depth each vertex is in at most $g$ sibling suffixes $X$. Hence these new heights sum to $\OT(rgm)$ at that scale. Each visit uses one stack, even for a large leaf or many incoming requests. There are $O(gN/\nu)$ visits at each depth by the leaf bound.

For a fixed history, we can forward a request only to the parent, without changing its height. Each starting row therefore contributes at most once per depth and at most $r$ times overall. At each node we compute the implicit term once for all incoming requests. Its internal histories do not multiply the number of callers at every depth.

We next count the rows used in homogeneous requests. In \eqref{eq:whole} the rows of $K_Q$ have the same height as the raw rows at the node where the path was sampled. These rows can start one homogeneous request per visit and preceding history. For \eqref{eq:merge} it is the original \emph{incoming} height that starts the new request. Include also the mandatory gaps to higher bands and the final identity rows. All these heights fit the preceding counts.

In a homogeneous request the right rows in \eqref{eq:raw} or \eqref{eq:switchraw} depend only on the sampled band, scale and fixed blocks $C$. All further stacks of rows on the right from \eqref{eq:cross} and \eqref{eq:whole} are common to every source for these blocks and choices of bands and quotas. They take a single stack of height $\OT(r|E_h|)$ for a sample in band $h$, regardless of the number of visits supplying starting rows. On the left, \eqref{eq:switch} keeps the incoming height. Thus a change of sample replaces the set of column indices without multiplying the number of rows. The homogeneous histories cost one additional factor of the form $\HH$, including in the auxiliary calls for \eqref{eq:whole}.

\subsection{Charging each product to its column}

We have bounded the number of histories and the total height of the matrices for each history. It remains to control their widths.

A new block column may be much narrower than an earlier band. If we recomputed the powers of that band's diagonal block for the new column, the width of the earlier band would enter \eqref{eq:tiles} again. We therefore charge each product to the block column that determines its width. The order of computation in \cref{sec:prep} ensures that its operands are available when we process that column.

Consider first a band $b$ of width $m=|E_b|$. We compute the powers of its $m\times m$ diagonal block and the sample sets of \cref{lem:hit} when we first process $b$. The $\OT(m^2)$ work on path incidences fits the same bound as the square products. At scale $\delta$ we stack $O(r\delta)$ lengths for $\OT(m/\delta)$ samples, so the stacked powers have both dimensions at most $\OT(rm)$. Restricting rows and forwarding requests within the band use at most $m$ columns, and the product in \eqref{eq:left} has one column per sample and length. We charge all this work to $b$. Later block columns reuse the powers and samples.

Now consider extending a path from $b$ to a block column $i$ of width at most $w$. In the explicit term of \eqref{eq:raw}, the right factor consists of rows of $U_{bi}$, so the product has at most $w$ columns regardless of the size of $b$. Its height is the number of raw rows. The same reasoning applies to the continuations in \eqref{eq:whole} and \eqref{eq:switchraw}. When we finish a path in \eqref{eq:finish}, the target again determines the width, but the product has one row per incoming row of the request. We counted the two kinds of rows separately because the products have different heights.

If the path enters a new band $h$, we can already prepare the next step when we process $h$. In \eqref{eq:double} the product $K_p(t)B_{hh}^q$ retains the old raw height and has $|E_h|$ columns. Preparing the sampled columns of $K_\sigma$ in \eqref{eq:switch} retains this height and uses $\OT(r|E_h|)$ columns after stacking. The products that form the new starting rows in \eqref{eq:merge} and \eqref{eq:switch} have the same width bound and retain the incoming height. The logarithmic factor in the size of a sample set therefore affects only the current stack. Each product incurs only a fixed number of logarithmic factors in $N$.

For each history we can reconstruct and sort the label list in $\OT(rN)$ time per incoming row. We tabulate $\Gamma_A$ once for that list and reuse it at every sample. By \cref{lem:price} the work at a sample is nearly linear in the number of lengths. Summing over the $\OT(m/\delta)$ samples at scale $\delta$ thus costs $\OT(rm)$ per row. This work fits \eqref{eq:tiles} up to polynomial factors in $r$, since $w\ge\nu$ gives $N\nu^{a-1}w\ge N$.

Finally, fix a history and sum \eqref{eq:tiles} over the products charged to a block column of width at most $w$. Up to polynomial factors in $r$, the heights sum to $\OT(gN)$ by \cref{sec:heights}. Padding adds at most $\nu$ rows per stack, hence another $\OT((gN/\nu)\nu)=\OT(gN)$ rows in total. Summing over histories and absorbing the polynomial factors in $r$ into $\HH$, we obtain
\[
 \OT\!\left(\HH\, gN\cdot N\nu^{a-1}w\right)
 =\OT\!\left(\HH\, gN^2\nu^{a-1}w\right).
\]
The resulting bound matches \eqref{eq:budget} and completes the proof of \cref{lem:scan}.

\section{Integer weights}\label{sec:integer}

We now prove \cref{thm:integer} by storing only the first finite score of each nondecreasing row and its subsequent strict increases. With integer weights each increase is at least one, so a row with finite scores in $[x,y]$ needs at most $y-x+1$ entries.

We divide the jobs into batches in deadline order. For each batch we update the \emph{early square} of the strict table just once. This square contains the rows and columns through the first deadline of the batch. For later end times we use a deadline tree inside the batch and save the state of each scan at every release event. Even these intermediate rows have short lists of distinct values. Their length depends on the size of the immediate parent in the tree.

Larger batches increase the cost of the deadline trees but reduce the number of early squares to update. We balance these two costs at the end of \cref{sec:chunks}.

\subsection{Storing rows at every level}\label{sec:integer-scan}

In this section $d$ again denotes the number of distinct weights and $U=\min\{P,W+1\}$, as in \cref{thm:integer}. Fill each batch with $b\in[n]$ jobs, except possibly the last. Within each batch use the binary deadline tree of \cref{sec:deadline-tree}, with the batch as its root. The artificial parent holds the full strict table for the jobs preceding the batch. The jobs preceding the batch form \emph{class zero}. They belong to the prefixes that define the saved blocks of $B$, but they are never labels. The backward argument in \cref{lem:report} still applies since no class-zero job can be the job chosen to pay for an edge.

For a new band $E_i$ start its block column $V_{\cdot i}$ at $B_{\cdot i}$ and keep $V_{ii}=B_{ii}$. To update the parent on leaving group $j$, use a terminal block column $i=j+1$ initialized to $Z(t,e)=0$ for $t\le e$ and $-\infty$ otherwise, for $e\in E_j$ or the single end $D_j$ if $E_j$ is empty. This cumulative choice gives the same reports as the identity columns, by \cref{lem:report} and the monotonicity of strict rows.

Scan the batch in decreasing release order with fixed ties. On processing a label $x$ of class $1\le c_x<i$, update every row $s\in E_h$ with $s\ge r_x$ and $h\le c_x$ by
\begin{equation}\label{eq:literal}
 V_{hi}(s,\cdot)\gets V_{hi}(s,\cdot)\oplus
 \left(w_x+\bigoplus_{\ell=h}^{c_x} V_{h\ell}(s,\cdot)V_{\ell i}\right).
\end{equation}
All operands on the right are taken just before the event. This update applies \cref{lem:sub} (page~\pageref{lem:sub}) to the current state with the singleton list $\{x\}$. Save each version of each nonterminal block column for the descendants. Its updates depend only on classes below its index. For the terminal column evaluate \eqref{eq:report} on page~\pageref{eq:report} with the current $V$ at each row $s$ after processing precisely the releases greater than $s$. Only at the batch root do we compute the terminal column differently, using one of the two algorithms described in \cref{sec:binary,sec:chunks}.

\subsection{Lists of improvements}

Store the first finite entry of each nondecreasing row and every subsequent strict increase, with their indices. Include the left boundary on restriction if its value is finite. The \emph{length} of a list is the number of entries it stores. Within each block column, a row of $V$ is nondecreasing since only the final entry of a path depends on the target end. On the full grid each list has length $O(nU)$ by the width $N$ and the range $[0,nW]$ of the finite integer scores.

Recall that for each group $i$ we compute two block columns. The \emph{entering block column} corresponds to the band $E_i$ and is computed when we enter the group. The \emph{terminal block column} is used when we return to its parent.

Within a batch, the lists in these columns can be much shorter than the full-grid bound $O(nU)$ suggests. Only jobs in the parent group can finish after its first deadline, so we can bound the list lengths in terms of the parent's size and strip width.

\begin{lemma}\label[lemma]{lem:short}
Consider a nonroot group whose parent has $m$ jobs and strip width $f$. At every event, each row of its entering block column and its terminal block column has list length $O(1+\min\{f,mW\})$. The same bound holds for pointwise maxima over any set of rows of either column.
\end{lemma}

\begin{proof}
The band has at most $f$ columns. For the other bound compare two finite entries at $e'<e$ in this band, using a winning row at $e$. All jobs finishing after $e'$ belong to the parent, since every earlier job is due by the parent's first deadline. We show that we can truncate the winning path within the same state at a loss of at most $(m+1)W$. If the block column has a single end, there is nothing to prove.

For the entering column let $B(u,e)$ be the final entry. If $u+P\le e'$, delete the jobs finishing after $e'$ in this gap. Otherwise all jobs of the gap finish after $e'$. If a paid edge $t\to u$ precedes it, then $u$ is at most the parent's first deadline. Replace that edge and the final entry by $B(t,e')$. This gap admits every job of $B(t,u)$, since it uses the same cutoff and a weakly longer prefix of the jobs. We lose the label of one edge in addition to the late jobs. With no preceding edge, any finite entry at $e'$ suffices.

For the terminal column we can stop at any vertex at most $e'$. If the path crosses $e'$ on an edge $t\to v$ with $t\le e'<v$, then $e'$ and $v$ are in the same band. If $t+P\le e'$, shorten this edge to $t\to e'$, keeping its label and all gap jobs finishing by $e'$. Otherwise stop at $t$. If even the first vertex exceeds $e'$, use any finite entry at $e'$. Only late jobs are lost. The resulting bounds on the range of integer scores prove the lemma.
\end{proof}

\phantomsection\label{loc:list-product}We call the following procedure for multiplying matrices represented by lists the \emph{list product}. To multiply a row $R$ by a matrix with nondecreasing rows, add each listed value $R(t)$ to the pointwise maximum of the right rows from $t$ to the end of the inner band. The suffix covers the entire constant interval starting at $t$. Extending past this interval is safe since $R(u)\ge R(t)$ for $u\ge t$. Form the suffix maxima once by merging lists backwards. Sort the shifted list entries and take running maxima. For list length bounds $l$ on the left and $h$ on the suffix maxima the product takes $\OT(lh)$ time per row after the sweep, taking both bounds at least one.

In \eqref{eq:literal} the two bounds are $O(nU)$ and $O(1+\min\{f,mW\})$ by \cref{lem:short}. The second bound also holds on the strip itself by deleting late jobs. Each nonroot group costs $\OT(bN nU(1+\min\{f,mW\}))$, including all $b$ events, $O(\log(2n))$ bands, reports, copies and suffix sweeps. At each depth across the batches, the parent sizes sum to $O(n)$ and the strip widths to $O(N)$, since parents have disjoint strips and each is counted at most twice. Hence $\sum(1+\min\{f,mW\})=O(\min\{N,n(W+1)\})=O(nU)$ per depth, giving a total over the nonroot groups of
\begin{equation}\label{eq:descendants}
                         \OT(N n^2 b U^2).
\end{equation}

\subsection{Updating the early square with few distinct weights}\label{sec:binary}

At the root it remains to update the early square, consisting of the rows and columns through the first deadline $D$ of the batch. We give two algorithms for this task. The first takes $\OT(dN(nU)^2)$ time per batch and is preferable when there are few distinct weights. The second, presented in \cref{sec:chunks}, takes $\OT(\sqrt b\,N(nU)^2)$ time per batch independently of $d$.

The first algorithm groups the pending labels by weight. Let $E=[0,D]$ and let $M$ be the strict table on $E$ before the batch. All labels have one class. Starting with the cumulative terminal matrix $Z$, we process each release event by \eqref{eq:literal} in the form
\[
 Z\gets\big(\id\oplus(w_x+\Pi_x M)\big)Z,
\]
where $\Pi_x M$ replaces rows $t<r_x$ by $-\infty$. We report row $s$ of $MZ$ after processing all releases greater than $s$. Jobs in different gaps are disjoint by the strict cutoff. We multiply powers of $M$ before deciding which jobs fill the placeholders. Even then, only $O(n)$ placeholders fit, so the $O(nU)$ bound on list lengths holds throughout.

We use the release tree of \cref{sec:tree} with $g=2$ and traverse it as described in \cref{sec:suffixes}. In a request all pending labels pass the release test on the suffix $S=X\cup Y$. Their factors are polynomials in $M(S,S)$, so they commute. For each distinct weight $w$ we prepare the positive parts of $(\id\oplus(w+M))^{2^k}$ for $2^k\le b$ by
\[
 G_{w,0}=w+M,\qquad G_{w,k+1}=G_{w,k}\oplus G_{w,k}G_{w,k}.
\]
These maxima over $qw+M^q$ for $1\le q\le 2^k$ have nondecreasing rows and nonincreasing columns. They restrict to suffixes by triangularity. Preparing them takes $\OT(dN(nU)^2)$ time.

To apply the entire pending list $A$ before splitting the request, we compute
\[
 R\prod_w\big(\id\oplus(w+M(S,S))\big)^{a_w},\qquad a_w=|\{x\in A:w_x=w\}|,
\]
by binary expansion of each multiplicity, including the identity choice for each bit. The positive terms have nondecreasing rows. We keep any initial row selector on $X$ separate until its first positive power.

The answer is the maximum of the contributions from $X$ and $Y$. We multiply the restriction to $X$ by the explicit rows there. We forward the restriction to $Y$, where the selector itself vanishes, to the parent's saved state with list $H_X$ alone. All pending factors have already been applied, and no path can return from $Y$ to $X$. Each request thus continues along just one chain. Since the release tree is binary, the row count of \cref{sec:heights} gives a total initial height of $O(N)$ per depth. Preparing suffix maxima once per saved interval and using the \hyperref[loc:list-product]{list product} gives $\OT(dN(nU)^2)$ time per batch.

\subsection{Updating the early square with many distinct weights}\label{sec:chunks}

We now give the second algorithm for the early square. Its running time is independent of the number $d$ of distinct weights.

Take $c=\lceil\sqrt b\rceil$. Partition $E$ into consecutive intervals of width $\lceil N/c\rceil$, truncating the last. In the reverse scan group releases within each interval into chunks of at most $c$ jobs. Ignore releases beyond $D$. There are $O(c+b/c)=O(c)$ chunks per batch.

Fix an interval $I$ and let $S$ be the suffix of $E$ consisting of all times after $I$. Write
\[
 M_{II}=M(I,I),\qquad M_{IS}=M(I,S),\qquad M_{SS}=M(S,S).
\]
Precompute, once per batch, $M^q$ for $1\le q\le c$ and $\bar M M^q$ for $0\le q<c$, successively multiplying on the right by $M$. Here $\bar M$ retains an entry of $M$ only if its column lies in a strictly later interval than its row. Triangularity gives
\[
 M_{SS}^q=M^q(S,S),\qquad M_{IS}M_{SS}^q=(\bar M M^q)(I,S).
\]
All positive powers have nondecreasing rows. The same holds for $\bar M$ and its products. The restrictions above follow because a path starting in $S$ stays in $S$, and $\bar M$ forces the first step from $I$ to land in $S$.

Every job in the chunk passes the release test throughout $S$. Write $Z_S^{\rm in}$ for the rows of $Z$ on $S$ at the start of the chunk. Let $A_i$ be the list of the first $i$ jobs of the chunk in scan order. Then $\Gamma_{A_i}(q)$ is the total weight of the $q$ heaviest jobs in this list. After the first $i$ factors of the chunk the rows on $S$ are
\begin{equation}\label{eq:chunk}
 Z_S^{(i)}=
 \left(\bigoplus_{q=0}^i (\Gamma_{A_i}(q)+M_{SS}^q)\right) Z_S^{\rm in}.
\end{equation}
Indeed, taking any $q$ of the factors gives the same power. Before the next factor compute
\begin{equation}\label{eq:bridge}
 (MZ)_I=M_{II} Z_I\oplus
 \left(\bigoplus_{q=0}^i (\Gamma_{A_i}(q)+M_{IS}M_{SS}^q)\right)Z_S^{\rm in}.
\end{equation}
In particular combine the shifted rows on the left \emph{before} the product with $Z_S^{\rm in}$. Before applying the factor for job $x$, report all still unreported rows $s\in I$ with $s\ge r_x$. Update $Z_I$ by taking the maximum with $w_x+(MZ)_I$ on rows $s\ge r_x$. Rows before $I$ are unaffected. At chunk exit use \eqref{eq:chunk}, combining the positive powers before multiplication and taking the identity term separately. After finishing an interval, report its remaining rows directly from $MZ$.

Preparing the powers costs $\OT(cN(nU)^2)$. Within one chunk the products in \eqref{eq:bridge} have total height at most $c|I|=O(N)$. A chunk exit or an interval's remaining reports also take height $O(N)$. Each such product costs $\OT((nU)^2)$ per row after the suffix sweep. At each event the suffix sweeps and the combination of at most $c$ lists per row of $I$ cost $\OT(NnU)$, including the maintenance of the top sums. All chunks and intervals thus cost $\OT(cN(nU)^2)$ per batch.

There are $O(n/b)$ batches. Using the faster of the two algorithms, we update the early square of each batch in $\OT(\min\{d,\sqrt b\}\,N(nU)^2)$ time. Adding the cost of the nonroot groups from \eqref{eq:descendants} gives the total running time
\[
 \OT\!\left(N n^2 U^2\left(b+\frac nb\min\{d,\sqrt b\}\right)\right).
\]
Take $b=\lceil\sqrt{nd}\rceil$ for $d\le n^{1/3}$ and $b=\lceil n^{2/3}\rceil$ otherwise. With $N=O(nP)$ these choices give the time bound in \cref{thm:integer}.

\section{Recovering a schedule}\label{sec:recovery}

Since the quota calculation may permute jobs among placeholders, we recover the selected jobs and their start times separately. For each finite entry of a strict table, we record the selected jobs and the start times of their slots and the left placeholder. The empty alternative contributes just that placeholder. At a maximum we keep one maximizing record, and at a product we concatenate the two records at the attaining index. Identity factors and terminal entries carry no starts. Whenever we add the weight of chosen labels, we record those labels. For $\Gamma_A(q)$ a pointer to the first $q$ labels of $A$ in decreasing weight order suffices.

In \eqref{eq:strict} job $x$ fills the placeholder at $t$. In a report the mandatory gap supplies the left placeholder, and every paid edge supplies one more. Substitution (\cref{lem:sub}, page~\pageref{lem:sub}) assigns the paying label to the final edge of the expanded block. We store the weights and labels of pending quotas with the chosen history. The quota arguments of \cref{sec:choose} guarantee that the recorded jobs can fill the placeholders they cover, even if their order has changed.

For integer weights we recover the jobs from the counts chosen in each product. For the powers in \cref{sec:binary}, we record how many placeholders each attaining term assigns to jobs of weight $w$. When applying a power, we choose that many jobs from its own disjoint block. All pass the release test on the suffix. In \eqref{eq:chunk} and \eqref{eq:bridge} we take the $q$ heaviest labels of the indicated chunk prefix.

In a \hyperref[loc:list-product]{list product}, a listed left endpoint $t$ may be paired with a suffix winner at $u\ge t$ in the permitted interval. The left schedule still fits by $u$, with extra idle time, and the right schedule uses its actual start $u$. Thus the same records work for list products and for extending an end time across a constant part of a row.

We represent each record by a binary tree. To concatenate two nonempty records, we create a node pointing to both. If one record is empty, we simply retain the other. Each arithmetic choice adds constant work to the list and product computations. At the final entry there are at most $n$ jobs and $n+1$ recorded start times. Expanding the record takes linear time in these lengths since each internal node has at least two nonempty children.

To recover the job order, we remove the initial placeholder, sort the starts and assign the selected jobs by the earliest-deadline rule of \cref{sec:edf} (page~\pageref{sec:edf}). A priority queue of released jobs gives $O(n\log(2n))$ time for this step. Finally, we reverse the recovered order if necessary and schedule the selected jobs in this order, starting each as early as possible with respect to the original release dates.

Both algorithms therefore construct an optimal schedule within the stated time bounds. Using only elementary operations, we obtain $n^{6+o(1)}$ time for arbitrary weights and $\OT(n^{9/2})$ time for integer weights bounded by a constant.

\section*{AI assistance}
I directed the research and used AI models, including Astra and Opus, to develop the ideas, algorithms and proofs presented in this paper and to draft and revise the manuscript.

\end{document}